\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm,top=27mm,bottom=28mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{RGB}{19,56,80}
\definecolor{accent}{RGB}{0,92,99}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent]{hyperref}
\hypersetup{pdftitle={Composite reflections saturate a three-step path test on prime products},
 pdfauthor={yong Li},pdfsubject={Number theory; sieve methods; bipartite graphs},
 pdfkeywords={prime products, arithmetic reflection, sieve, path counting}}
\makeatletter
\def\ps@paper{\def\@oddhead{\small\color{ink}\sffamily yong Li\hfil Reflected prime products\quad\textbar\quad\thepage}%
\let\@evenhead\@oddhead\def\@oddfoot{}\let\@evenfoot\@oddfoot}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\PP}{\mathbb P}
\newcommand{\XX}{\mathcal X}
\newcommand{\JJ}{\mathcal J}
\newcommand{\II}{\mathcal I}
\newcommand{\EE}{\mathcal E}
\newcommand{\TT}{\mathcal T}

\newcommand{\one}{\mathbf{1}}
\newcommand{\pmin}{P^-}
\newcommand{\ph}{\varphi}
\newcommand{\aaid}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\bn}{B_{\rm ref}}
\newcommand{\pc}{p_{\rm ref}}
\newcommand{\src}{A_{\rm pr}}
\newcommand{\rg}{\mathfrak r}
\newcommand{\eps}{\varepsilon}

\title{\bfseries\color{ink} Composite reflections saturate a three-step path test on prime products}
\author{yong Li}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.8em}
\begin{abstract}
Fix an even integer $N$. Join primes $q,u$ in a prescribed product
window when $N-qu$ is prime. Three edges $qu,su,sr$ suggest the
fourth product $qr$. Can a degree-normalized count of these paths
detect that the original reflections were prime? We construct graphs
on the same prime coordinates with only composite reflections.
Ordering edges by least prime factor gives a uniform formula for
the path count at every interior product, with an explicit local
factor and a real integral. After logarithmic rescaling and
truncation, these graphs attain the maximum possible score on
complementary products up to a lower-order boundary term. For almost
all even $N$ one can do this with exactly as many edges as the
prime-reflection graph, and with no edge in common. This is a
limitation of the specified test, not a bound on the number of
Goldbach representations.
\end{abstract}

\section{The test and the question}\label{sec:intro}

A prime and a product of two primes behave very differently under
factorization. That difference need not survive an operation that
keeps the factors but changes their partners. Suppose that $q,s,u,r$
are primes and that
\[
            N-qu,\qquad N-su,\qquad N-sr
\]
are prime. The three products form a path from $q$ to $r$ in a
bipartite graph. The fourth corner $qr$ is unambiguously defined:
\[
 \begin{array}{c|cc}
       & u&r\\ \hline
    q  & qu & \color{accent}{\boldsymbol{qr}}\\
    s  & su & sr
 \end{array}
 \qquad\qquad (qu)(sr)=(su)(qr).
\]
The identity alone says nothing about the factorization of $N-qr$.
A more demanding test asks whether $N-qr$ can itself be obtained as
the fourth corner of a second path. Such an event certifies two
complementary semiprimes. Which part of this certificate actually
requires the three initial prime reflections?

The motivation comes from attempts to separate primes from restricted
semiprimes in binary additive problems, as in the setting of Li and
Liu~\cite{LL}. Bo\.zek~\cite{Bozek} uses a different graph: its arcs
record prime divisors of reflections of primes. We instead keep both
factors of a product as the coordinates of an edge. Our path weights
are standard bipartite resource-allocation weights with immediate
returns removed; compare Zhou, Ren, Medo and Zhang~\cite{Zhou}.
We study their arithmetic response, not a new graph weighting rule.

Comparison sequences play an important role in limitations of sieves;
see, for example, Ford and Maynard~\cite{FM}. Here the comparison
preserves the integer product map and the addition law exactly. It
does not preserve arbitrary Type I or Type II data. A test directly
looking for the deliberately inserted prime factors distinguishes
our graphs. What fails is the inference from high \emph{path scores}
to primality of the source reflections.

\subsection{Coordinates and scores}

Throughout, $N$ is a sufficiently large even integer, $h=\log N$,
$\PP$ is the set of primes, and $\pmin(n)$ denotes the least prime
factor of $n>1$. Set $a=2/5$, $b=3/5$ and $\ell=b-a$. We use the intervals
\[
 \II=(aN,bN),\qquad J=[N^{.43},N^{.44}),\qquad
 \JJ=\{q\in J\cap\PP:q\nmid N\}.
\]
The edge space and its set of products are
\[
 \EE=\{(q,r):q\in\JJ,\ r\in\PP,\ qr\in\II\},\qquad
 \XX=\{qr:(q,r)\in\EE\}.
\]
Here $r>aN^{.56}>\sqrt N$ and $q<\sqrt N$. Thus a product in
$\XX$ has just one admissible orientation. A graph $A\subseteq\EE$
will also denote its indicator matrix. Its row and column degrees
are $d_q$ and $e_r$. Our reference graph and its size are
\[
             \src=\{(q,r)\in\EE:N-qr\in\PP\},\qquad B=|\src|.
\]
For $x=qr\in\XX$ set
\begin{equation}\label{eq:path}
 m_A(x)=\sum_{\substack{u\ne r,\ s\ne q\\
              (q,u),(s,u),(s,r)\in A}}\frac{1}{e_u d_s},
 \qquad w_A(x)=\min\{1,h\,m_A(x)\}.
\end{equation}
Both functions are zero outside $\XX$. The fourth edge need not
belong to $A$ and is not required to be absent either. The denominators
are degrees in the \emph{whole} graph. Without the restrictions on
returns or on the output window, the matrix is
$A D_e^{-1} A^{\mathsf T} D_d^{-1} A$, with diagonal degree matrices
and zero inverses at isolated vertices. It has the same margins as
$A$. In particular $\sum_x m_A(x)\le |A|$.

The logarithmic rescaling compares $|A|$ of order $N/h^2$, up to a
local factor, with $|\XX|$ of order $N/h$. The cap prevents a single
product from counting for more than one. Our first observable is
\begin{equation}\label{eq:L}
 L(A)=\sum_{x\in\XX}\min\{w_A(x),w_A(N-x)\},\qquad
 F=\#\{x\in\XX:N-x\in\XX\}.
\end{equation}
We count oriented positions, not unordered pairs. Certainly $L(A)\le F$.
We give an uncapped formula too, since saturation can conceal
differences between the original counts.

\subsection{A same-size comparison}

Use the following constants, with products over primes:
\begin{align*}
 \Sigma_N&=\prod_{\substack{p\mid N\\p>2}}\frac{p-1}{p-2},&
 W_N&=\frac{\Sigma_N N}{h^2},&
 C_2&=\prod_{p>2}\left(1-\frac{1}{(p-1)^2}\right),\\
 A_0&=\int_{.43}^{.44}\frac{dt}{t(1-t)},&
 G&=\ell A_0,&
 \bn&=2C_2 G W_N .
\end{align*}
We have $|\XX|\sim GN/h$ by the prime number theorem and partial
summation. The factor $2C_2\Sigma_N$ is the binary singular series
for even $N$. We do not assume $B\sim\bn$ pointwise.

For $Z>1$, list all edges $(q,r)\in\EE$ with
\begin{equation}\label{eq:band}
                  Z\le\pmin(N-qr)<Z^2
\end{equation}
in increasing order of $\pmin(N-qr)$, breaking ties lexicographically
in $(q,r)$. Write $A_k(Z)$ for the first $k$ edges. No test of a
fourth corner or of a complementary pair enters this ordering.

\begin{theorem}[Saturation at prescribed size]\label{th:main}
Fix $H>1$. For every sufficiently small fixed $\delta>0$, put
$Z=N^\delta$. For all sufficiently large even $N$ the list reaches
$\lfloor H\bn\rfloor$. For every integer $.98\bn\le k\le H\bn$,
all edges of $A_k(Z)$ have composite reflections, and
\begin{align}
 w_{A_k(Z)}(qr)&=1
 \quad\text{if }qr\in\XX,\quad q\in J^\circ,\quad (N-qr,15)=1,
 \label{eq:cap}\\
 0\le F-L(A_k(Z))&\ll W_N/h,
 \label{eq:dom}
\end{align}
where $J^\circ=[1.6N^{.43},N^{.44}/1.6]$.
The same conclusions hold for $Z=\exp(\sqrt h)$.
\end{theorem}

\begin{corollary}[Disjoint sources]\label{cor:disjoint}
For almost all even $N$, one may take $k=B$ in the theorem. Then
$A_B(Z)\cap\src=\varnothing$ and
\[
 L(A_B(Z))\ge L(\src)-O(W_N/h),\qquad
 L(A_B(Z))=(2C_2 G A_0+o(1))W_N .
\]
\end{corollary}

Here almost all means outside $o(X)$ exceptions among the even
integers in $[X,2X]$, in the sense of convergence in density.
The corollary follows from the calibration in Section~\ref{sec:average}.
It does not assert that the two graphs have the same degree sequence
or that $L(\src)$ is large. The comparison graph nearly maximizes
the observable even if the prime graph does not.

\section{The pointwise path profile}\label{sec:profile}

Two factors account for the dependence on the output. The real
factor, for $a\le y\le b$, is
\begin{equation}\label{eq:g}
 g(y)=\frac{1}{\ell^2 y^2}
 \iint_{\substack{a<z,v<b\\a<zv/y<b}}zv\,dz\,dv .
\end{equation}
For $x\in\XX$ the arithmetic factor is
\begin{equation}\label{eq:R}
 \rg_N(x)=
 \prod_{\substack{p>2,\ p\nmid N\\p\mid N-x}}
       \left(1-\frac{1}{(p-2)^2}\right)
 \prod_{\substack{p>2,\ p\nmid N\\p\nmid N-x}}
       \left(1+\frac{1}{(p-2)^3}\right).
\end{equation}
Except for a possible zero at 3, this product is bounded above and
below by positive absolute constants. Put $\pc=2C_2\Sigma_N/h$, so
$\bn=\pc GN/h$.

\begin{theorem}[Uniform profile]\label{th:profile}
Let $\lambda=k/\bn$ range over a fixed compact subinterval of
$(0,\infty)$. For either choice of $Z$ in Theorem~\ref{th:main},
and all $x=qr\in\XX$ with $q\in J^\circ$, one has
\begin{equation}\label{eq:profile}
 m_{A_k(Z)}(x)=(1+\theta)\lambda\pc\,\rg_N(x)\,g(x/N).
\end{equation}
For $Z=\exp(\sqrt h)$ one has $\sup|\theta|\to0$. For every
$\eps>0$, the bound $\sup|\theta|\le\eps$ holds for every
sufficiently small fixed $\delta>0$ and all sufficiently large $N$
when $Z=N^\delta$. If $\rg_N(x)=0$, the count is exactly zero.
Moreover, each prime $c$ with $ct\in\II$ for some real $t\in J^\circ$
has positive column degree in $A_k(Z)$.
\end{theorem}

The two error statements are different. Fixed-power roughness is
obtained at a prescribed precision, not with a claimed asymptotic
for a fixed sifting parameter.

There are three steps to the formula. In a small rectangle of
possible intermediate primes $(s,u)$, sieve first in $s$. The
two residues excluded by $N-su$ and $N-sr$ coincide at primes
dividing $u-r$. Expanding the correction for these coincidences
allows a second sieve, in $u$, which gives $\rg_N(x)$. Finally,
integrating the reciprocal degrees over the rectangle gives $g$.
We derive the threshold first, assuming Theorem~\ref{th:profile}.

\subsection{How much density is needed?}

Substituting $t=zv/y$ in~\eqref{eq:g} gives
\[
 g(y)=\ell^{-2}\int_a^b t\min\{\log(ty/a^2),\log(b^2/(ty))\}\,dt .
\]
The integrand is concave in $\log y$, so a minimum occurs at an
endpoint. At $a,b$ the integrals give, respectively,
\[
 \frac{2b^2\log(b/a)-b^2+a^2}{4\ell^2},\qquad
 g_*=\frac{b^2-a^2-2a^2\log(b/a)}{4\ell^2}.
\]
The second is smaller and exceeds $.438$. For $(N-x,15)=1$, put
\[
 D_*=\prod_{p\ge7}\left(1-\frac1{(p-2)^2}\right),\qquad
 \lambda_*=\left(4C_2\,\frac{28}{27}\,D_*\,g_*\right)^{-1}.
\]
Indeed, $\Sigma_N\rg_N(x)\ge 2(28/27)D_*$: the prime 3 contributes
2 whether or not it divides $N$, and 5 contributes either $4/3$ or
$28/27$. All larger primes contribute at least their factor in $D_*$.

\begin{proposition}[Threshold for this ordering]\label{prop:threshold}
For $Z=\exp(\sqrt h)$, fixed $\lambda>0$, and
$k=\lfloor\lambda\bn\rfloor$,
\[
 \liminf_{\substack{N\to\infty\\2\mid N}}\ 
 \min_{\substack{x=qr\in\XX,\ q\in J^\circ\\(N-x,15)=1}}
                h\,m_{A_k(Z)}(x)=\lambda/\lambda_* .
\]
In particular, above $\lambda_*$ all these corners eventually
saturate, whereas below it some such corners fail to saturate
infinitely often.
\end{proposition}

\begin{proof}
The lower bound follows from~\eqref{eq:profile}. For the reverse
bound take $N$ a power of 2 and fix $T\ge7$. For each odd $p\le T$
choose $q\equiv1\pmod p$, and choose $r\equiv-N\pmod p$ for
$p=3,5$, $r\equiv N\pmod p$ for $7\le p\le T$. These are reduced
classes. The prime number theorem for a fixed modulus gives a prime
$q\in[N^{.435},2N^{.435}]$ and then a prime $r$ with
$b-\eta<qr/N<b$ for any fixed small $\eta>0$ and sufficiently large
$N$. Thus $\Sigma_N=1$ and every prescribed local minimum is attained.
The remaining factors change the product by $1+O(1/T)$ uniformly.
Let $\eta$ tend to zero and $T$ to infinity. The sets in the minimum
are nonempty for every large even $N$ by choosing reduced classes
just modulo 15 that avoid $qr\equiv N$ at 3 and 5.
\end{proof}

This threshold is not an extremal assertion about \emph{all} graphs
or about the more restricted set counted by $F$. Numerically
$.9017<\lambda_*<.9020$. For instance, truncate both products at
$M=10^4$: the partial products for $C_2,D_*$ lie in
$(.660168,.660169)$ and $(.922286,.922287)$, respectively.
The omitted factors contribute multipliers between $1-1/M$
and 1 for $C_2$, and between $1-1/(M-1)$ and 1 for $D_*$,
by telescoping over all integers.

For the convenient constant in~\eqref{eq:cap}, note that
\[
 D_*\ \ge\prod_{\substack{n\ge5\\n\ {\rm odd}}}(1-n^{-2})
 =9\pi/32
\]
by Wallis' product. Also $C_2>.65$ by multiplying through 199 and
bounding the remaining loss by $\sum_{n\ge199}n^{-2}$. Hence
\[
 .99\cdot .98\cdot4\cdot .65\cdot (7\pi/24)\cdot .438>1 .
\]
Theorem~\ref{th:profile} at one percent precision proves~\eqref{eq:cap}.
We treat the ends of $J$ in Section~\ref{sec:paired}.

\section{Counting the source edges}\label{sec:sieve}

We give the details of the sieve input. A dependence between the two
intermediate vertices matters even for the leading term. In particular,
replacing the three primality conditions by independent probabilities
would miss the local factor in~\eqref{eq:R}.

\subsection{An interval of least prime factors}

Write $\Delta=\log Z/h$, so $\Delta$ is either a small fixed
$\delta$ or $h^{-1/2}$. For a parameter $\tau$ in a fixed compact
subinterval of $(0,\infty)$ define
\[
 \xi=\tau e^\gamma\Delta,\qquad U=Z^{1/(1-\xi)},\qquad
 \chi(n)=\one_{\{Z\le\pmin(n)<U\}} .
\]
Here $\gamma$ is Euler's constant. Take $\Delta$ small enough that
$\xi<1/2$ and $Z^2<N^{.05}$. The intermediate graph $A(\tau)$
consists of edges $(q,r)\in\EE$ with $\chi(N-qr)=1$. This family
is nested as $\tau$ increases.

In Sections~\ref{sec:sieve} and~\ref{sec:path}, write $f\simeq g$
for $|f-g|\le\eps g$ with the following quantifiers: for any fixed
$\eps>0$, take $\Delta$ sufficiently small and then $N$ sufficiently
large, uniformly in the indicated ranges. In the moving case this
means that the relative error tends to zero. Fixed positive mesh
widths may affect how large $N$ has to be.

Put
\[
 m_0=\begin{cases}3&3\nmid N,\\1&3\mid N,\end{cases}
 \qquad
 V=\prod_{\substack{5\le p<Z\\p\nmid N}}\left(1-\frac1{p-1}\right),
 \qquad \rho=\frac{\xi V}{\ph(m_0)}.
\]
Then
\begin{equation}\label{eq:rho}
 \rho=(1+o(1))\,\tau\pc.
\end{equation}
In fact $V/\ph(m_0)$ includes the correct factor at 3. Use
$1-1/(p-1)=(1-1/p)(1-1/(p-1)^2)$ and Mertens' formula. Extending
the factors for $p\mid N$ beyond $Z$ costs $O(h/(Z\log Z))$ in
relative error. The resulting product is
$(1+o(1))\,2e^{-\gamma}C_2\Sigma_N/\log Z$.

\subsection{A uniform one-variable estimate}

Below $v$ runs through primes in an interval $D_0$ of length
comparable to its scale $T$, contained in $[cT,CT]$, where
$N^{.43}\ll T\ll N^{.57}$. Comparability constants are fixed.
Write $J_0=\int_{D_0}dv/\log v$.
Take $j=1$ or 2 distinct prime coefficients $a_i>U$, all at most $N$,
with $N-a_i v$ positive and comparable to $N$ on the interval.
At a prime $p\ge5$ let $\nu_p$ be the number of distinct nonzero
roots of the forms $N-a_i v$ modulo $p$.

\begin{lemma}[One or two forms]\label{lem:sift}
Restrict $v$ to one reduced class modulo $m_0$ on which none of
the forms vanishes modulo 3. The number with
$\prod_{i=1}^j\chi(N-a_i v)=1$ is
\begin{equation}\label{eq:sift}
 \simeq\ \frac{J_0}{\ph(m_0)}\,\xi^j
                 \prod_{5\le p<Z}\left(1-\frac{\nu_p}{p-1}\right).
\end{equation}
For one form one may additionally impose $v\equiv r\bmod d$,
where $d\le N^{.02}$ is squarefree, supported on primes
$5\le p<Z$ not dividing $N$, and $(r,d)=1$.
If $(N-a_1r,d)>1$ the count is zero. Otherwise divide the main
term by $\ph(d)$ and omit the local factors for $p\mid d$.
In this last assertion the relative error is supplemented by
additive errors whose absolute sum over $d$ is $O_A(T h^{-A})$
for every fixed $A>0$.
\end{lemma}

\begin{proof}
When $m_0=1$, variables and coefficients are large primes and 3
automatically causes no obstruction. All forms are odd. At the
remaining primes, begin by excluding roots up to $Z$ for all the
forms. For a subset of $i$ forms, extend the exclusion to $U$ on
those forms. Apply the fundamental lemma of the combinatorial sieve
at level $D=N^{.08}$; see~\cite[Corollary 19]{Tao4}. The densities
are at most $2/(p-1)$ for $p\ge5$, so the dimension bound is uniform
by Mertens' formula, also after omitting the primes of $d$. The
relative error is $O(\exp(-\log D/\log U))$ apart from the
progression remainders.

For clarity, let $E(m)$ denote the maximum discrepancy of the
prime count in $D_0$ over reduced classes modulo $m$ from
$J_0/\ph(m)$. For a squarefree sieve modulus $f$ prime to $m_0d$
there are at most $2^{\omega(f)}$ reduced classes modulo $m_0df$,
where $\omega$ counts distinct prime divisors. Summing the absolute
remainders even over the extra $d$ costs at most
\[
 \sum_{m\le 3N^{.10}} \tau_0(m)^3 E(m)\ll_A T h^{-A},
\]
where $\tau_0$ is the divisor function. Indeed each modulus occurs
with at most divisor-function multiplicity. Cauchy--Schwarz, the
Bombieri--Vinogradov theorem~\cite[Theorem 17]{Tao3}, and
$E(m)\ll T\tau_0(m)/m$ give the bound, since the squared weight
costs only a fixed power of $h$. Here $3N^{.10}$ is well below
$T^{1/2}$ by a fixed power. Passing to prime counts in intervals
uses partial summation and the negligible prime powers.

At $Z\le p<U$ the number of roots is $i$ except possibly at primes
dividing $N$ or a nonzero coefficient difference. Their total
reciprocal mass is $O(h/(Z\log Z))$. Thus the extra product is
\[
  (\log Z/\log U)^i(1+o(\xi^2))=(1-\xi)^i(1+o(\xi^2)).
\]
For the moving cutoff one uses Mertens' formula with an error
$O_A((\log Z)^{-A})$ for arbitrary fixed $A$, by partial summation
from the prime number theorem. Inclusion--exclusion over the
extensions gives $\xi^j$. The relative loss in the sieve error is
at most a constant times $\xi^{-2}$, harmless since
$\Delta^{-2}\exp(-.04/\Delta)\to0$. For $d=1$ the additive
remainders are absorbed in the relative error: the product in
\eqref{eq:sift} is $\gg(\log Z)^{-j}$.
\end{proof}

\begin{corollary}\label{cor:deg}
We have $|A(\tau)|\simeq\tau\bn$. For each $s\in\JJ$,
\[
 d_s(\tau)\simeq \rho\,\frac{\ell N}{s\log(N/s)} .
\]
For a prime $u$ with $(aN/u,bN/u)\subset J$,
\[
 e_u(\tau)\simeq \rho\,\frac{\ell N}{u\log(N/u)} .
\]
\end{corollary}
\begin{proof}
For one form there is exactly one admissible class modulo $m_0$.
Lemma~\ref{lem:sift} gives the displayed estimates; deleting primes
dividing $N$ from the first coordinate costs $O(1)$ per column.
Sum the row estimate using
$\sum_{q\in\JJ}1/(q\log(N/q))\sim A_0/h$, then use~\eqref{eq:rho}.
\end{proof}

\section{Counting paths with a common vertex}\label{sec:path}

\subsection{The local correction}

Fix $x=qr\in\XX$ with $q\in J^\circ$. Use the coordinates
\[
         y=x/N,\qquad z=qu/N,\qquad v=sr/N,\qquad su/N=zv/y.
\]
Take a rectangle $D_z\times D_v$ of fixed positive side lengths
contained in $a<z,v,zv/y<b$. Here $s/q=v/y\in(2/3,3/2)$, so
the whole $s$ interval lies in $J$. Write $J_u,J_s$ for the
logarithmic integrals of the corresponding prime intervals in
$u,s$, respectively.

\begin{lemma}\label{lem:rect}
The number of paths $(q,u),(s,u),(s,r)$ in $A(\tau)$ in this
rectangle, with $u\ne r$ and $s\ne q$, is
\[
                      \simeq J_u J_s\,\rho^3\rg_N(x).
\]
This holds uniformly for fixed side lengths and all admissible
positions of the rectangle.
\end{lemma}

\begin{proof}
If $3\nmid N$, each edge product must be $-N\bmod 3$.
Consequently $qr$ must be $-N\bmod 3$ as well. In the other class
both sides vanish. In the admissible case we must have
$u\equiv r,\ s\equiv q\bmod m_0$. The two residue restrictions
cost $\ph(m_0)^{-2}$, not $\ph(m_0)^{-3}$.

First fix $u\ne r$ with $\chi(N-qu)=1$ and the indicated residue.
Apply Lemma~\ref{lem:sift} in the prime variable $s$ to $N-us$
and $N-rs$. At $p\nmid N$, $5\le p<Z$, two roots coalesce
exactly when $p\mid u-r$. Write
\[
 V_2=\prod_{\substack{5\le p<Z\\p\nmid N}}\left(1-\frac2{p-1}\right),
 \qquad \alpha(d)=\prod_{p\mid d}\frac1{p-3}
\]
for squarefree $d$ composed of primes in this product, with
$\alpha(1)=1$ and zero weight elsewhere. The count of $s$ is
\begin{equation}\label{eq:collision}
       \simeq \frac{J_s}{\ph(m_0)}\,\xi^2 V_2
                           \sum_{d\mid u-r}\alpha(d).
\end{equation}
Removing $s=q$ and primes dividing $N$ costs $O(1)$, negligible
against the uniform lower bound for this count. In particular the
two root conditions have not been treated as independent.

For $u\ne r$ the part of the divisor sum with $d>N^{.02}$ is
$O(N^{-.02+o(1)})$, since $\alpha(d)\le d^{-1}(5/2)^{\omega(d)}$
and $0<|u-r|\ll N$. For the remaining terms apply the progression
part of Lemma~\ref{lem:sift} to $N-qu$ in the prime variable $u$.
The condition $(d,N-x)=1$ is forced. Compared with the term for
$d=1$, the main term gains a factor
\[
       \frac1{\ph(d)}
           \prod_{p\mid d}\left(1-\frac1{p-1}\right)^{-1}
       =\prod_{p\mid d}\frac1{p-2}.
\]
The additive remainders are summable because $\alpha(d)\le1$.
Removing $u=r$ from the truncated sum costs $O(N^{.02})$, also
negligible. Completing the main term in $d$ has relative error
$O(N^{-.02+o(1)})$ by summing $d^{-2+o(1)}$. The number of paths is
therefore, to our prescribed precision,
\begin{equation}\label{eq:pathcount}
 \frac{J_u J_s}{\ph(m_0)^2}\,\xi^3 V V_2
 \prod_{\substack{5\le p<Z\\p\nmid N(N-x)}}
                \left(1+\frac{1}{(p-2)(p-3)}\right).
\end{equation}

Divide by $J_uJ_s\rho^3$. The factor for 3 is $\ph(m_0)$.
At $p\ge5$, $p\nmid N$, the contribution of $V_2/V^2$ is
$1-1/(p-2)^2$. When $p\nmid N-x$, the extra factor
in~\eqref{eq:pathcount} changes this to $1+1/(p-2)^3$.
These are exactly the two alternatives in~\eqref{eq:R}.
The tail for $p\ge Z$ costs $1+O(1/Z)$ uniformly.
\end{proof}

\subsection{Normalization and exact edge counts}

\begin{proof}[Proof of Theorem~\ref{th:profile}]
For any participating $u$, the whole interval $(aN/u,bN/u)$
lies in $J$, since each possible first coordinate is between
$2q/3$ and $3q/2$. Thus Corollary~\ref{cor:deg} gives, uniformly,
\[
 \frac1{e_u(\tau)d_s(\tau)}
    \simeq\frac{us\,(\log q)(\log r)}{\rho^2\ell^2 N^2}.
\]
On a small rectangle the product $J_uJ_s$ is asymptotic to
\[
          \frac{N^2 |D_z|\,|D_v|}{qr(\log q)(\log r)}.
\]
Since $us/(qr)=zv/y^2$, Lemma~\ref{lem:rect} and Riemann
summation give
\begin{equation}\label{eq:inter}
               m_{A(\tau)}(x)\simeq \rho\,\rg_N(x)g(y).
\end{equation}
For the upper sum, on each mesh square meeting the boundary count
all pairs in the square satisfying the three band conditions,
temporarily dropping the window for $su$. The proof of
Lemma~\ref{lem:rect} still applies, as $su/N$ stays in a fixed
compact subinterval of $(0,1)$: $b^2/a=.9$. Use the full graph
degree bounds only for the paths actually retained. The boundary
squares have total area $O(\text{mesh size})$ uniformly in $y$.
The positive minimum of $g$ permits relative error control.
This argument fixes the mesh before taking the sieve precision
and $N$ sufficiently large.

It remains to pass from bands to prefixes. The normalized path count
need not be monotone under edge insertion. For a small fixed
$0<\eta<1/2$, take $\tau_\pm=(1\pm\eta)\lambda$. By the size estimate
with relative error less than $\eta/3$,
\[
 A(\tau_-)\subseteq A_k(Z)\subseteq A(\tau_+).
\]
Both bands lie inside the list. For a lower bound take paths of
the smaller band but degrees of the larger; for an upper bound
reverse those roles. The full intervals just noted ensure positive
degrees even in the smaller band at all relevant intermediate
vertices. Thus relative to $\lambda\pc\rg_N(x)g(y)$ the two
bounds, up to the prescribed errors, are
\[
      \frac{(1-\eta)^3}{(1+\eta)^2}
          \qquad\text{and}\qquad
      \frac{(1+\eta)^3}{(1-\eta)^2}.
\]
First choose $\eta$ for the desired precision, then apply the
estimates uniformly in $\tau_\pm$. Ties do not matter.
The zero case was settled modulo 3. Finally, $ct\in\II$ with
$t\in J^\circ$ implies $(aN/c,bN/c)\subset J$, so
Corollary~\ref{cor:deg} in the smaller band gives $e_c>0$.
\end{proof}

\section{Complementary products and an active large factor}\label{sec:paired}

We consider a second test to separate failure of a second path
from failure of a single shared factor. Let
$\TT(A)=\{c:e_c>0\}$, and put
\[
 Y(A)=\sum_{x\in\XX} w_A(x)\,
   \one_{\{\exists\,c\in\TT(A),\, t\in J\cap\mathbb Z:
           \ N-x=ct,\ (t,N)=1,\ \pmin(t)\ge N^{.20}\}} .
\]
In this definition $c$ has already appeared in an edge, but $t$
need not be a vertex. Since $c>\sqrt N$, it is unique if it exists.
A composite $t$ must be $ij$ with primes
$N^{.20}\le i\le j<N^{.24}$. Define the unweighted count
\[
 K=\#\{x\in\XX:N-x=cij,\ c,i,j\in\PP,\ c>\sqrt N,\
                 N^{.20}\le i\le j,\ ij\in J\}.
\]
The case $i=j$ is allowed. A prime $t$ gives a position counted
by $F$. Thus, without a distributional assumption,
\begin{equation}\label{eq:chain}
        L(A)\le Y(A)\le F+K,\qquad L(A)\le F.
\end{equation}
For the first inequality, a path ending at the second corner
supplies its last prime as an active column.

\begin{lemma}[Boundary loss]\label{lem:boundary}
In $F$ write $x=qr$, $N-x=ct$ with $t\in\JJ$; in $K$ write
$t=ij$. Then $F+K\ll W_N$. The part with either $q$ or $t$
outside $J^\circ$ is $O(W_N/h)$.
\end{lemma}

\begin{proof}
We have $(q,t)=1$ since $q\nmid N$, and $(t,N)=1$ since $r$ is
prime and $r>t$. Fix $q,t$. All possibilities are on the line
\[
 r=r_0+tj,\qquad c=c_0-qj,\qquad j\in\mathbb Z,
\]
with $j$ in an interval of length $O(M)$, $M=N/(qt)>N^{.12}$.
For $p\nmid Nqt$ there are two forbidden roots for primality of
$r,c$; their determinant is $N$. At primes dividing $Nqt$ one
root suffices. The ordinary two-dimensional upper sieve therefore
gives $O(\Sigma_N M/h^2)$ choices. Indeed, sieve up to $M^{1/20}$
with level $M^{1/2}$; the remainder is
$O(\sum_{d\le M^{1/2}}2^{\omega(d)})=O(M^{1/2}\log M)$,
and the primes of $qt$ exceed the sifting limit. Both desired
primes exceed it as well.

The reciprocal sums over $q$ and $t$ are bounded. Their restrictions
to a fixed multiplicative neighborhood of either endpoint of $J$
are $O(1/h)$ by partial summation over primes. When $t=ij$,
first fix $i$: the corresponding $j$ lies in a fixed-ratio interval
above $N^{.20}$, and $\sum_i 1/i=O(1)$ in the indicated range.
Summing the bound proves both claims.
\end{proof}

\begin{theorem}[Two tests, one ordering]\label{th:two}
Under the hypotheses of Theorem~\ref{th:main}, for $A=A_k(Z)$,
\[
 0\le F-L(A)\ll W_N/h,\qquad
 0\le F+K-Y(A)\ll W_N/h .
\]
\end{theorem}

\begin{proof}
Remove the boundary in Lemma~\ref{lem:boundary}. At each remaining
position of $F$ both $x$ and $N-x$ satisfy~\eqref{eq:cap}, since all
four primes exceed 5. At a position of $K$ the corner $x$ satisfies
the same condition, and its complementary prime $c$ is active by
Theorem~\ref{th:profile}. Apply~\eqref{eq:chain}. This also completes
the proof of Theorem~\ref{th:main}.
\end{proof}

This is a pointwise statement for each sufficiently large even $N$.
It is an additive comparison and gives no positive lower bound if
the target sets themselves are too small. The second estimate shows
why keeping a large prime factor active need not distinguish a prime
quotient from a product of two primes: the comparison graph collects
essentially all the positions of \emph{both} types.

\section{What genuine prime sources do force}\label{sec:expand}

The comparison does not mean that the paths have no arithmetic
content. In particular, they need not return to the source set.
Here is a conditional expansion statement in which the assumption
is size, not a density estimate for prime pairs.

\begin{proposition}\label{prop:genuine}
Fix $\eta>0$. If $A\subseteq\src$ and $|A|\ge\eta W_N$, then
\[
 \sum_{\substack{x\in\XX\\N-x\ {\rm composite}}}w_A(x)
                      \gg_\eta N/h .
\]
In particular the conclusion concerns distinct integer products and
excludes all prime reflections, not just the edges of $A$.
\end{proposition}

\begin{proof}
We first record upper bounds. On fixed-ratio intervals with
$q,s\asymp Q$, $r,u\asymp R$, $QR\asymp N$, the usual upper
sieve gives
\begin{align}
 d_q&\ll\Sigma_N R/h^2,\qquad e_r\ll\Sigma_N Q/h^2, \label{eq:degree}\\
 \#\{u:\ u,N-qu,N-su\in\PP,\ qu,su\in\II\}
  &\ll \frac{\Sigma_N^2R}{h^3}
                 \prod_{\substack{p\mid q-s\\p\ge5}}(1+3/p)
                  \qquad(q\ne s).\label{eq:three}
\end{align}
In~\eqref{eq:degree} we may use the whole incident interval.
For a subinterval of fixed relative length one can instead use
its length in the numerator with an absolute implied constant
once $N$ is large enough. To see these bounds, ignore 2 and 3,
sieve to the twentieth root of the interval length and take level
its square root. The usual two or three forbidden classes collapse
to one at primes of $N$; in~\eqref{eq:three} they collapse to
two at other primes dividing $q-s$. The product corrections are
bounded by the displayed ones up to convergent Euler products.
The remaining errors are bounded by a sum of $3^{\omega(d)}$ up to
the level. In particular $B\ll W_N$ by summing over $q$.

For fixed $q,r$ the number of admissible paths is
\begin{equation}\label{eq:capath}
                         \ll\Sigma_N^3N/h^5.
\end{equation}
Indeed, sum~\eqref{eq:three} over $s\ne q$ for which $s,N-sr$
are prime. Expand the correction product as
$\sum_{d\mid q-s,\ (d,6)=1}\mu^2(d)3^{\omega(d)}/d$.
For $d\le Q^{1/4}$, sieve $s\equiv q\bmod d$, omitting primes
of $d$. The bound is
\[
 \ll \frac{\Sigma_N Q}{d h^2}
                   \prod_{p\mid d}(1-2/p)^{-1}.
\]
The weighted $d$-series converges. Larger divisors cost
$Q^{-1/4+o(1)}$ per $s$ before sieving, which suffices.

Partition the two axes into intervals of ratio $1+\epsilon$.
Discard boxes not wholly inside the product window. This loses
$O(\epsilon W_N)$ edges by the subinterval bound at the two window
ends. There are $O_\epsilon(h)$ boxes meeting the window, with
$O(Q/h)$ and $O(R/h)$ vertices in a box. Within each retained
box repeatedly delete rows of local degree below
$\theta\Sigma_N R/h^2$ and columns of local degree below
$\theta\Sigma_N Q/h^2$. The total cost is $O_\epsilon(\theta W_N)$
by charging each deleted vertex once per box. Choose $\epsilon$
and then $\theta$ small in terms of $\eta$ so that at least
$|A|/2$ edges remain.

Count paths inside the surviving boxes, using the original
denominators in~\eqref{eq:path}, and denote this part by $m_0(x)$.
Now each middle edge has at each end a positive fraction of its
original neighbors available, even after excluding returns.
Moreover, each endpoint product determines its box, so the
local lower degree bounds and~\eqref{eq:capath} give
\[
        \sum_x m_0(x)\gg_\eta |A|,\qquad
        \max_x m_0(x)\ll_\eta \Sigma_N/h .
\]
Since $\Sigma_N\ll\log\log N$ by Mertens' estimate (split at
$\log N$), the total on the $B$ prime reflections is
$O_\eta(W_N\Sigma_N/h)=o(|A|)$. Finally
$w_A(x)\gg_\eta (h/\Sigma_N)m_0(x)$, proving the claim.
\end{proof}

This accounts for a large pool of composite reflections. It gives
no reason why their large prime factors, if present, should occur
as columns of the same graph. That is a different requirement.

\section{Calibrating the size on even integers}\label{sec:average}

We include the following standard mean-square argument because the
restriction to a factor interval and the direction of the comparison
are important here. This is the almost-all method for binary additive
problems, as in Estermann~\cite{Est} and Vaughan~\cite{Vaughan}.
It is not an assertion for every even integer.

\begin{proposition}\label{prop:typical}
Put
\[
 A_1=\int_{.43}^{.44}\frac{\log((s-.20)/.20)}{s(1-s)}\,ds,\qquad
 \beta_0=2C_2 G.
\]
In density on the even integers,
\[
          (B,F,K)/W_N=\beta_0(1,A_0,A_1)+o(1).
\]
\end{proposition}

\begin{proof}
Take $X\le N\le 2X$, write $l=\log X$, and first freeze the powers
in the factor restrictions at $X$ instead of $N$. Each changed
boundary for the small factor is a fixed-ratio band. Its reciprocal
sum is $O(1/l)$ for a prime or a product $ij$, by the argument of
Lemma~\ref{lem:boundary}. The same bound applies if a single small
prime coordinate is in such a band. Thus the number of changed
summands of one type in $[.4X,1.2X]$ is $O(X/l^2)$ by summing
over the largest prime. Each has $O(X/l)$ partners. The large
factor automatically exceeds $\sqrt{2X}$ for large $X$. Dropping
the restrictions $q\nmid N$ on either side costs $o(X^2/l^2)$
pairs in total: a violation gives a common prime divisor
$p\gg X^{.43}$, and one may sum $O((X/p)^2)$ over these primes.

We may therefore count pairs $x+y=N$ in fixed rectangular boxes
$D_1\times D_2\subset[.4X,1.2X]^2$. The first variable is always
a restricted semiprime; the second is a prime, another such
semiprime, or a product $cij$ as in $K$. For now impose no other
window condition. Write $S_j(\alpha)$ for the exponential sum
over the corresponding set in $D_j$, using
$\mathrm e(t)=\exp(2\pi i t)$. Each integer has multiplicity at
most one because the largest prime is unique, and $i\le j$
orders the remaining factors.

\paragraph{Minor arcs.}
Put $P=l^{40}$. Use arcs of radius $2P/X$ about the reduced
fractions of denominator at most $P$, modulo one. Off these arcs
there is a reduced approximation $a'/d$ with
$P<d\le X/P$ and $|\alpha-a'/d|\le d^{-2}$ by Dirichlet's
approximation theorem. Split $S_1$ into dyadic boxes
$q\asymp M,r\asymp R$, $MR\asymp X$. Apply Cauchy--Schwarz in
$q$, dropping its primality condition in the second moment.
For each pair of primes $r,r'$ the admissible integers $q$ form
an interval. Consequently
\begin{align*}
 |S_{1,\mathrm{box}}|^2
 &\ll MR\left(M+\sum_{1\le j\le 2R}
                  \min\{M,\|\alpha j\|^{-1}\}\right)\\
 &\ll MR\left(M+(R/d+1)(M+d\log(2d))\right),
\end{align*}
where $\|\cdot\|$ is distance to the nearest integer. For the
last step split into intervals of length at most $d/2$ and use
spacing at least $1/(2d)$ on the circle within each interval.
Both $M$ and $R$ exceed fixed powers of $X$. Even allowing
$O(l^2)$ boxes gives $\sup_{\rm minor}|S_1|\ll Xl^{-10}$.
By Bessel and $\int_0^1 |S_2|^2\ll X$, the minor arc coefficients
of $S_1 S_2$ have squared sum $\ll X^3l^{-20}$. Their total
absolute contribution over the stated range of $N$ is $o(X^2/l^2)$.

\paragraph{Major arcs.}
For $\alpha=a'/d+t$ on a major arc we have for either variable
\[
 S_j(\alpha)=\frac{\mu(d)}{\ph(d)}\int_{D_j} g_j(v)\mathrm e(tv)\,dv
                          +O_A(Xl^{-A})
\]
for every fixed $A>0$. For a prime use $g_j(v)=1/\log v$.
For a product use $g_j(v)=\sum_m 1/(m\log(v/m))$, with $m$
running over the allowed frozen small factors $q$ or $ij$.
All prime factors of $m$ exceed $P$, so multiplication by $m$
permutes the reduced classes. Apply the Siegel--Walfisz theorem
\cite[Corollary 11.21]{MV} to the large prime and use partial
summation. The cost of $1+|t|X$ is logarithmic to a fixed power,
and $\sum_m 1/m$ is bounded.

Uniformly on these intervals, $g_j(v)=(c_j+o(1))/l$, where the
constants for primes, semiprimes and three factors are respectively
$1,A_0,A_1$. This follows by prime partial summation. In the last
case put $s=\log(ij)/l$ and $u=\log i/l$; the inner integral is
\[
        \int_{.20}^{s/2}\frac{du}{u(s-u)}
                     =\frac1s\log\frac{s-.20}{.20}.
\]
The diagonal $i=j$ has negligible reciprocal mass.

Keep the full $g_j$ until after Fourier inversion. Its integral
against $\mathrm e(tv)$ is $\ll l^{-1}\min(X,|t|^{-1})$ by
monotonicity. Extending the two-factor integral to all real $t$
therefore costs $O(X/(P l^2))$ times the absolute singular sum.
For the Ramanujan sums $c_d(N)$ the divisor formula gives
\[
       \frac1X\sum_{X\le N\le2X}|c_d(N)|\ll\tau_0(d).
\]
Since $\sum_d\mu^2(d)\tau_0(d)/\ph(d)^2$ converges, this extension
and completion of the singular series cost $o(X^2/l^2)$ in total
absolute error. On even integers the completed series is
\[
       \sum_{d\ge1}\frac{\mu^2(d)c_d(N)}{\ph(d)^2}
                   =2C_2\Sigma_N .
\]
The real integral is $\int_{D_1\cap(N-D_2)}g_1(v)g_2(N-v)\,dv$.

\paragraph{Restoring the window.}
Sandwich $a(x+y)<x<b(x+y)$ between unions of boxes of side
$\epsilon X$. On $x+y=N$ the boundary boxes cost $O(\epsilon X)$
in length. The singular series has bounded average by the same
divisor estimate. Sum over a fixed grid and then let $\epsilon$
decrease. The slice length is $\ell N$; replacing $l$ by $\log N$
does not affect the main term. We obtain total absolute error
$o(X^2/l^2)$ in each of the three formulas. As $W_N\gg X/l^2$,
the assertion follows.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:disjoint}]
By Proposition~\ref{prop:typical}, $B/\bn\to1$ in density.
Use Theorem~\ref{th:main} with, say, $H=2$ and set $k=B$ whenever
the size lies in its range. The disjointness follows from
\eqref{eq:band}, and $L(\src)\le F$ gives the comparison.
\end{proof}

\section{Interpretation and an open question}

For scale, the three typical coefficients of $W_N$ are
\[
 \begin{array}{c|ccc}
 &B&F&K\\ \hline
 \text{coefficient (approximately)}
 &0.010745&0.000437&0.000070
 \end{array}
\]
The same graph made entirely from composite reflections therefore
has $L/W_N\to\beta_0A_0$ and $Y/W_N\to\beta_0(A_0+A_1)$ in
density when matched in size. This is not just saturation of an
upper bound which might usually be zero.

There is also a direct check on a proposed lower-bound strategy.
If some fixed $\eta<\beta_0$ and $\sigma>0$ satisfy
\[
    B>\eta W_N\quad\Longrightarrow\quad
    Y(\src)\ge\sigma B-o(W_N)
\]
for every large even $N$, then $\sigma\le A_0+A_1$ by
\eqref{eq:chain} and Proposition~\ref{prop:typical}. For $L$ the
corresponding ceiling is $A_0$. No such upper restriction deduced
from typical values supplies a lower bound at exceptional integers.

The pointwise question left open is whether there are fixed
$0<\eta<\beta_0$ and $\sigma>0$ for which the displayed implication
holds. Proposition~\ref{prop:genuine} produces many new products,
but does not attach an active large prime to their reflections.
Theorem~\ref{th:two} shows that a proof relying only on properties
shared by the composite graphs would already have to force
complementary products without using the primality of the original
reflections. Neither result excludes an argument exploiting a further
joint restriction imposed by that primality.

\paragraph{Use of AI.}
This exploratory study was developed with substantial assistance
from OpenAI's ChatGPT, including parallel AI agents. AI assistance
covered the choice of the statistic, mathematical arguments and
counterexamples, literature searches, drafting, and numerical checks.
The numerical checks are not formal verification of the proofs.

\end{document}